\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\usepackage{xurl}
\usepackage{bookmark}
\hypersetup{pdftitle={Maximal slopes of exterior powers and Weyl modules of Hermitian lattices},pdfauthor={Yan Ru Pei},pdfkeywords={Arakelov geometry, Hermitian lattices, Euclidean lattices, maximal slope, canonical polygon, exterior powers, Weyl modules, tensor semistability, Bost conjecture, Andre question}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\cO}{\mathcal O}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\Nm}{\operatorname{Nm}}
\newcommand{\Pf}{\operatorname{Pf}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\meanv}{\operatorname{mean}_v}
\newcommand{\mumax}{\mu_{\max}}
\newcommand{\mumin}{\mu_{\min}}

\title{Maximal slopes of exterior powers and Weyl modules of Hermitian lattices}
\author{Yan Ru Pei\\[-1pt]{\small Independent researcher}}
\date{November 30, 2026\\[3pt]{\small\href{https://doi.org/10.5281/zenodo.24705596}{DOI 10.5281/zenodo.24705596}}}

\begin{document}
\maketitle

\begin{abstract}
Let $U$ be a Hermitian lattice of rank $\delta$ over the ring of integers of a number field, with canonical polygon $p_U$. Chen and Yuan have recently proved that the maximal slope is additive on tensor products. We record what this gives for exterior powers and for the Weyl-module lattices $L_\nu(U)$ of a recent paper in Anthropic's formal-mathematics release. For every $U$ and every $c$, $p_U(c)\le\mumax(\wedge^cU)\le p_U(c)+\frac12\ln\min(c!,(\delta-c)!)$, and $\mumax(\wedge^cU)=p_U(c)$ whenever the semistable quotients of the canonical filtration of $U$ have rank at most $4$. For every shape $\nu$, $\mumax(L_\nu(U))$ exceeds $p_U(\nu)$ by at most $\frac12\sum_ga_g\ln\min(g!,(\delta-g)!)$, summed over the columns of lengths $g\in[2,\delta-2]$; so $\mumax(L_\nu(U))\le p_U(\nu)$ when all column lengths lie in $\{1,\delta-1,\delta\}$ or all semistable quotients of the canonical filtration have rank at most $4$ (for instance if $\delta\le4$), which removes the term $\frac12\ln\rk L_\nu(U)$ from the bounds known for these shapes. The identity $\mumax(\wedge^cU)=p_U(c)$ for all $U$ of rank at most $\delta$ is equivalent to an affirmative answer to André's question on exterior powers of semistable lattices in these ranks, which contains Bost's tensor conjecture. A Pfaffian argument, or Bost and Chen's determinant bound, bounds the degree of a saturated rank-one submodule of $\wedge^2U$ spanned by a tensor of rank $2r$ by $p_U(2)-\frac12\ln r$. André's question remains open for $\delta\ge5$ and $2\le c\le\delta-2$.
\end{abstract}

\section{Results}\label{sec:results}

Let $E$ be a number field of degree $N$, with ring of integers $\cO$ and set $V$ of Archimedean places. A \emph{lattice over $\cO$} (Hermitian vector bundle over $\operatorname{Spec}\cO$) is a finitely generated projective $\cO$-module $U$ with a positive definite symmetric or Hermitian form $h_v$ on $U_v=U\otimes E_v$ for each $v\in V$; tensor products, duals and exterior powers carry the induced metrics, with $\|x_1\wedge\dots\wedge x_c\|_v^2=\det h_v(x_a,x_b)$ on $\wedge^cU$ \cite[Definition~10.3]{ant26p1}. We use the normalized degree, the slope $\mu=\deg/\rk$, the maximal and minimal slopes $\mumax$, $\mumin$ (over saturated submodules and quotients), and semistability, $\mumax(U)=\mu(U)$, of \cite[Definition~10.4]{ant26p1}. A lattice $U$ of rank $\delta$ has a canonical filtration $0=U_0\subsetneq\dots\subsetneq U_s=U$ whose quotients $\Gamma_i=U_i/U_{i-1}$ are semistable, of ranks $r_i$ and decreasing slopes; its canonical polygon $p_U\colon[0,\delta]\to\R$ is the least concave majorant of the degrees of saturated submodules, with vertices $(\rk U_i,\deg U_i)$ \cite[Corollary~10.8, Definition~10.9]{ant26p1}. For semistable $U$, $p_U(c)=c\mu(U)$.

\paragraph{The questions.} André asked whether the exterior and symmetric powers of a semistable Hermitian lattice are semistable \cite[Section~3.5, Question~1]{andre11}. The symmetric half is false for the quotient metric \cite[Remarque~6.4]{gr13}; the exterior half is open. A recent paper in Anthropic's formal-mathematics release \cite{ant26p1} studies the Weyl-module lattices $L_\nu(U)$: for a shape $\nu=\sum_ga_g\omega_g$ (a partition with $a_g$ columns of length $g\le\delta$), $L_\nu(U)$ is the saturated submodule of $T_\nu(U)=\bigotimes_g(\wedge^gU)^{\otimes a_g}$ spanned by the flag vectors, with the induced metric \cite[Definition~15.10]{ant26p1}; $L_{\omega_c}(U)=\wedge^cU$, and $L_{m\omega_1}(U)$ consists of the symmetric tensors in $U^{\otimes m}$. With $p_U(\nu)=\sum_ga_gp_U(g)$ and $d(\nu)=\rk L_\nu(U)\cdot\prod_{i<\delta}i!$, it proves \cite[Theorem~25.1(a)]{ant26p1}
\begin{equation}\label{eq:251}
\textstyle\sum_ga_g\deg W_g\le\mumax(L_\nu(U))\le p_U(\nu)+\frac12\ln d(\nu)
\end{equation}
for every chain $(W_g)$ of saturated submodules of ranks $g$. Its Remark~25.18 lists the stronger known cases: $\mumax(\wedge^cU)=p_U(c)$ for $c\in\{1,\delta-1,\delta\}$, and $\mumax(\wedge^2U)\le p_U(2)$ if $\delta=4$; hence $\mumax(L_\nu(U))\le p_U(\nu)+\frac12\ln\rk L_\nu(U)$ for the shapes whose column lengths lie in $\{1,\delta-1,\delta\}$ and for all shapes if $\delta\le4$; and, for semistable $U$, the error term $\frac12\ln\bigl(\rk L_\nu(U)\prod_{g=2}^{\delta-2}g!^{a_g}\bigr)$ \cite[Remark~25.18, pp.~168--169]{ant26p1}. Remark~25.20 of \cite{ant26p1} (p.~170) asks two questions: \textbf{(Q1)} whether $\mumax(\wedge^cU)=p_U(c)$ always holds (for semistable $U$ this is André's question for exterior powers), and \textbf{(Q2)} whether $\rk L_\nu(U)$ can replace $d(\nu)$ in~\eqref{eq:251}.

Chen and Yuan have since proved Bost's conjecture: $\mumax$ is additive on tensor products \cite[Theorem~1.2]{chenyuan26} (Theorem~\ref{thm:cy} below). They do not treat exterior powers; we record what their theorem gives.

\paragraph{Exterior powers.} For integers $r\ge1$ and $0\le e\le r$ put $\kappa(r,e)=0$ if $r\le4$ or $e\in\{0,1,r-1,r\}$, and $\kappa(r,e)=\frac12\ln\min(e!,(r-e)!)$ otherwise. For $U$ as above and $0\le c\le\delta$ let
\[
\eta_U(c)=\max\Bigl\{\textstyle\sum_i\kappa(r_i,e_i)\;:\;0\le e_i\le r_i,\ \sum_ie_i=c\Bigr\}\ \le\ \tfrac12\ln\min\bigl(c!,(\delta-c)!\bigr).
\]
Thus $\eta_U(c)=0$ if $c\in\{0,1,\delta-1,\delta\}$ or if every $\Gamma_i$ has rank at most $4$.

\begin{theorem}\label{thm:ext}
For every lattice $U$ of rank $\delta\ge1$ over $\cO$ and every $0\le c\le\delta$,
\[
p_U(c)\ \le\ \mumax(\wedge^cU)\ \le\ p_U(c)+\eta_U(c)\ \le\ p_U(c)+\tfrac12\ln\min\bigl(c!,(\delta-c)!\bigr).
\]
In particular $\mumax(\wedge^cU)=p_U(c)$ if every semistable quotient $\Gamma_i$ of the canonical filtration of $U$ has rank at most $4$. For semistable $U$, $p_U(c)=c\mu(U)$.
\end{theorem}

\begin{corollary}[(Q1) is André's question]\label{cor:equiv}
Fix $E$ and $\delta\ge1$. The following are equivalent: \emph{(i)} for every semistable lattice $\Gamma$ over $\cO$ of rank $r\le\delta$ and every $0\le e\le r$, $\wedge^e\Gamma$ is semistable; \emph{(ii)} $\mumax(\wedge^cU)=p_U(c)$ for every lattice $U$ over $\cO$ of rank at most $\delta$ and every $0\le c\le\rk U$. Both hold if $\delta\le4$. If they hold, then $\mumax(L_\nu(U))\le p_U(\nu)$ for every such $U$ and every shape $\nu$.
\end{corollary}

\paragraph{Weyl modules.} For a shape $\nu=\sum_ga_g\omega_g$ let $\nu^\circ=\sum_{2\le g\le\delta-2}a_g\omega_g$ be its part with column lengths in $[2,\delta-2]$.

\begin{theorem}\label{thm:weyl}
Let $U$ be a lattice of rank $\delta$ over $\cO$ and $\nu=\sum_ga_g\omega_g\ne0$ a shape.
\begin{enumerate}
\item[(a)] $\mumax(L_\nu(U))\le\sum_ga_g\mumax(\wedge^gU)\le p_U(\nu)+\sum_{2\le g\le\delta-2}a_g\eta_U(g)$, and the last sum is at most $\frac12\sum_{2\le g\le\delta-2}a_g\ln\min(g!,(\delta-g)!)$.
\item[(b)] For all shapes $\nu,\nu'$, $\mumax(L_{\nu+\nu'}(U))\le\mumax(L_\nu(U))+\mumax(L_{\nu'}(U))$. If $\nu^\circ\ne0$, then $\mumax(L_\nu(U))\le p_U(\nu)+\frac12\ln d(\nu^\circ)$, and $d(\nu^\circ)\le d(\nu)$.
\item[(c)] If all column lengths of $\nu$ lie in $\{1,\delta-1,\delta\}$, or $\delta\le4$, or every $\Gamma_i$ has rank at most $4$, then $\mumax(L_\nu(U))\le p_U(\nu)$, with equality if every column length of $\nu$ is the rank of a term of the canonical filtration.
\end{enumerate}
\end{theorem}

Part~(c) removes the term $\frac12\ln\rk L_\nu(U)$ from the bounds of \cite[Remark~25.18]{ant26p1} for the first two kinds of shapes, for which (Q2) was already answered there; for $\delta\ge5$ and $U$ whose canonical quotients have rank at most $4$ it answers (Q2) for all shapes. Parts (a) and (b) are complementary: for $\nu=m\omega_1+\omega_2$ and $\delta\ge5$ the error in (a) is at most $\frac12\ln2$, while $\frac12\ln d(\nu)$ grows like $\frac{\delta-1}2\ln m$; for $\nu=m\omega_g$, $2\le g\le\delta-2$, (b) is~\eqref{eq:251} and (a) can be linear in $m$. In general the inequality asked for in (Q2) holds for $U$ and $\nu$ if $\min\bigl(\sum_ga_g\eta_U(g),\frac12\ln d(\nu^\circ)\bigr)\le\frac12\ln\rk L_\nu(U)$.

\paragraph{Rank-one submodules of $\wedge^2U$.} An element $\theta\ne0$ of $\wedge^2U_E$ has \emph{rank} $2r$ if $\theta=\sum_{k=1}^rx_k\wedge y_k$ with linearly independent $x_1,y_1,\dots,x_r,y_r\in U_E$; its \emph{support} is the span of these vectors, the least subspace $P$ with $\theta\in\wedge^2P$.

\begin{theorem}\label{thm:pf}
Let $U$ be a lattice of rank $\delta\ge2$ over $\cO$.
\begin{enumerate}
\item[(a)] Let $\theta\in\wedge^2U$ have rank $2r\ge2$, let $W\subseteq U$ be the saturated submodule whose $E$-span is the support of $\theta$, and $\ell=\wedge^2U\cap E\theta$. Then
\[
\deg\ell\ \le\ \tfrac1r\deg W-\tfrac12\ln r\ \le\ p_U(2)-\tfrac12\ln r.
\]
\item[(b)] Every saturated rank-one submodule of $\wedge^{\delta-2}U$ has degree at most $p_U(\delta-2)$.
\item[(c)] If $U$ is semistable, every saturated submodule of rank one or of corank one of $\wedge^2U$ or of $\wedge^{\delta-2}U$ has slope at most that of the ambient lattice.
\end{enumerate}
\end{theorem}

\paragraph{Tensor products inside exterior powers.}

\begin{proposition}\label{prop:bost}
Let $E_1,\dots,E_c$ $(c\ge2)$ be semistable lattices over $\cO$. If, after scaling the metrics of the $E_i$ by constants so that their slopes agree, $\wedge^c(E_1\perp\dots\perp E_c)$ is semistable, then $E_1\otimes\dots\otimes E_c$ is semistable. In particular, an affirmative answer to André's question for $\wedge^2$ in rank $a+b$ implies that tensor products of semistable lattices of ranks $a$ and $b$ are semistable.
\end{proposition}

So André's exterior question contains Bost's conjecture (for $c=2$, $\delta=7$ it would have given the ranks $3\times4$, beyond \cite[Theorem~B]{bostchen13}). It does not follow formally from \cite{chenyuan26}, as the natural maps between $\wedge^cU$ and $U^{\otimes c}$ have norm $\sqrt{c!}$ (\cite[Section~3.1]{andre11} for $U^{\otimes c}\to\wedge^cU$; $\alpha_c$ is its adjoint); in the geometric setting in characteristic~$0$, $\wedge^c$ is a direct summand of $\otimes^c$.

\paragraph{What is new.} The ingredients are known: the antisymmetrization map \cite[Section~3.1]{andre11}, \cite[proof of Théorème~7.1]{gr13}; duality between $\wedge^c$ and $\wedge^{\delta-c}$; isotropy of destabilizing subspaces \cite[Corollary~4.3]{cou23}; the case $\delta=4$ \cite[Remark~25.18]{ant26p1}; the determinant bound of \cite[Proposition~4.2]{bostchen13}; above all, the theorem of Chen and Yuan. Theorem~\ref{thm:pf}(a) also follows from \cite[Proposition~4.2, (53)]{bostchen13}: the tensor $\alpha_2(\theta)\in U^{\otimes2}$ has rank $2r$, and its image in both factors is the $E$-span of $W$, and $\alpha_2$ multiplies norms by $\sqrt2$ (Lemma~\ref{lem:alt}), so (53) gives $\deg\ell-\frac12\ln2\le2\mu(W)-\frac12\ln(2r)$. We include the direct Pfaffian proof; parts (b) and (c) follow from (a) by duality. The general bound stated in \cite[Théorème~7.1]{gr13} is $\mumax(\wedge^cU)\le c\,\mumax(U)+\frac12\ln\frac{\delta!}{(\delta-c)!}$; the map $\alpha_c$ combined with \cite[Theorem~A]{bostchen13} gives $c\,\mumax(U)+\frac12\ln c!+\frac{c-1}2\ln\delta$ instead, which is smaller for $c=2$, $\delta\ge4$. Theorem~\ref{thm:ext} improves both terms of either bound. To our knowledge the following are new: the upper bound of Theorem~\ref{thm:ext} for $c\notin\{1,\delta-1,\delta\}$ and $\delta\ge5$, with its exact case; Corollary~\ref{cor:equiv}; Theorem~\ref{thm:weyl}; and Proposition~\ref{prop:bost}. We did not find them in \cite{andre11,gr13,chen09,bostchen13,cou23,ant26p1,chenyuan26} or in arXiv submissions through November~27, 2026. Theorems~\ref{thm:ext} and~\ref{thm:weyl} and Corollary~\ref{cor:equiv} are short consequences of \cite{chenyuan26}; Proposition~\ref{prop:bost} is elementary.

\section{Tools}\label{sec:tools}

\begin{theorem}[Chen--Yuan]\label{thm:cy}
For nonzero lattices $M_1,\dots,M_k$ over $\cO$, $\mumax(M_1\otimes\dots\otimes M_k)=\sum_i\mumax(M_i)$.
\end{theorem}

\begin{proof}[Source]
This is \cite[Theorem~1.2]{chenyuan26}, for finite families, on the adelic curve of $E$: its places, with the absolute values extending those of $\Q_p$ and $\R$ and the measure $[E_v:\Q_v]/N$. A lattice $M$ gives the norms $h_v^{1/2}$ at $v\in V$ and, at a finite place, the norm with unit ball $M\otimes\cO_v$, a sup norm in a basis of this free module (if $e$ is a basis of $M_E$ contained in $M$, then $\bigoplus_i\cO e_i$ has finite index in $M$, so these norms are the sup norms in $e$ at all but finitely many finite places; the distance to the reference norm family of $e$ is thus bounded and supported on finitely many places, and domination follows from \cite[(2.2)]{chenyuan26} as in \cite[Section~2.6]{chenyuan26}; measurability is automatic, the set of places being countable); $\varepsilon$-tensor norms of sup norms are sup norms in the product basis, so tensor products correspond. Subspaces $W_E\subseteq M_E$ with the induced norms correspond to the saturated submodules $M\cap W_E$, which are direct summands, and for rank one the adelic degree $-\sum_v\frac{[E_v:\Q_v]}N\ln\|e\|_v$ of $\mathfrak ae$ is $-\frac1N\ln\Nm(\mathfrak a)-\meanv\ln\|e\|_v=\deg(\mathfrak ae)$ \cite[Definition~10.4]{ant26p1}. This is the number-field form of Bost's conjecture in \cite[Section~1.2]{chenyuan26}, stated in their abstract as a consequence of Theorem~1.2.
\end{proof}

We use the properties (Additivity), (Index), (Images), (Duality), (Tensor products) of \cite[Lemma~10.5]{ant26p1}, the slope inequality \cite[Lemma~10.6]{ant26p1}: \emph{an $\cO$-linear map $f\colon M\to M'$ with $\mumin(M)\ge t$, $\mumax(M')<t$ and $\|f\|_v\le1$ for all $v$ is zero}, and \cite[Theorem~10.7(d)]{ant26p1}: \emph{if $0=Y_0\subsetneq\dots\subsetneq Y_p=M$ are saturated submodules, then $\mumax(M)\le\max_i\mumax(Y_i/Y_{i-1})$}. A saturated submodule of a saturated submodule is saturated. A pseudo-basis of $M$ is a decomposition $M=\bigoplus_{i\le m}\mathfrak a_ie_i$ with fractional ideals $\mathfrak a_i$; one exists adapted to any saturated submodule $A$, i.e.\ with $A=\bigoplus_{i\le a}\mathfrak a_ie_i$ \cite[proof of Lemma~10.5]{ant26p1}. For $S\subseteq[m]=\{1,\dots,m\}$ write $\mathfrak a_S=\prod_{i\in S}\mathfrak a_i$ and $e_S=\bigwedge_{i\in S}e_i$ in increasing order; then $\wedge^cM=\bigoplus_{|S|=c}\mathfrak a_Se_S$.

\begin{lemma}\label{lem:basic}
Let $M\ne0$ be a lattice and $L$ a lattice of rank one.
\begin{enumerate}
\item[(a)] $W\mapsto W\otimes L$ is a bijection between the saturated submodules of $M$ and of $M\otimes L$, and $\mu(W\otimes L)=\mu(W)+\deg L$. Hence $\mumax(M\otimes L)=\mumax(M)+\deg L$.
\item[(b)] If $\Gamma$ is semistable, then $\Gamma^\vee$ is semistable of slope $-\mu(\Gamma)$.
\item[(c)] Let $U$ have canonical quotients $\Gamma_i$ of ranks $r_i$. If $0\le e_i\le r_i$ and $\sum_ie_i=c$, then $\sum_ie_i\mu(\Gamma_i)\le p_U(c)$. The function $t\mapsto p_U(t)/t$ is nonincreasing on $(0,\delta]$, and $p_{U^\vee}(c)=p_U(\delta-c)-\deg U$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) With a pseudo-basis adapted to $W$, of rank $g$, and $L=\mathfrak bf$, $(M\otimes L)\cap(W_E\otimes f)=\bigoplus_{i\le g}\mathfrak a_i\mathfrak b\,e_i\otimes f=W\otimes L$, and every subspace of $M_E\otimes f$ is of the form $W_E\otimes f$; the slope is given by (Tensor products). (b) By (Duality), $\mumax(\Gamma^\vee)=-\mumin(\Gamma)=-\mu(\Gamma)=\mu(\Gamma^\vee)$, since $\mumin(\Gamma)=\mu(\Gamma)$ for semistable $\Gamma$ \cite[end of the proof of Lemma~10.5]{ant26p1}. (c) The successive slopes $\mu_1(U)\ge\dots\ge\mu_\delta(U)$ consist of $\mu(\Gamma_i)$ repeated $r_i$ times, and $p_U(c)=\sum_{j\le c}\mu_j(U)$ \cite[Definition~10.9]{ant26p1}; $\sum_ie_i\mu(\Gamma_i)$ is a sum of $c$ of them, hence at most the sum of the $c$ largest. The second assertion holds because $p_U$ is concave with $p_U(0)=0$. The canonical filtration of $U^\vee$ has the quotients $\Gamma_s^\vee,\dots,\Gamma_1^\vee$ \cite[Corollary~10.8(c)]{ant26p1}, so $\mu_j(U^\vee)=-\mu_{\delta+1-j}(U)$ and $p_{U^\vee}(c)=-\sum_{j>\delta-c}\mu_j(U)=p_U(\delta-c)-\deg U$.
\end{proof}

\begin{lemma}[Duality]\label{lem:dual}
Let $M$ be a lattice of rank $m$ and $0\le c\le m$.
\begin{enumerate}
\item[(a)] The map $\wedge^c(M^\vee)\to(\wedge^cM)^\vee$, $f_1\wedge\dots\wedge f_c\mapsto\bigl(x_1\wedge\dots\wedge x_c\mapsto\det(f_a(x_b))\bigr)$, is an isometric isomorphism.
\item[(b)] The wedge product $\beta(x,y)=x\wedge y$ induces an isometric isomorphism $\beta^\flat\colon\wedge^cM\to(\wedge^{m-c}M)^\vee\otimes\wedge^mM$.
\item[(c)] $\mumax(\wedge^cM)=\deg M-\mumin(\wedge^{m-c}M)$ and $\mumin(\wedge^cM)=-\mumax(\wedge^c(M^\vee))$.
\end{enumerate}
\end{lemma}

\begin{proof}
Take a pseudo-basis; then $M^\vee=\bigoplus_i\mathfrak a_i^{-1}e_i^\vee$ with the dual basis \cite[proof of Lemma~10.5]{ant26p1}. The map (a) sends $\bigwedge_{i\in S}e_i^\vee$ to the dual basis vector $e_S^\vee$ of $e_S$, hence $\mathfrak a_S^{-1}\bigwedge_{i\in S}e_i^\vee$ onto $\mathfrak a_S^{-1}e_S^\vee$, and is bijective. In (b), $e_S\wedge e_T=\pm e_{[m]}$ if $T=[m]\setminus S$ and $0$ otherwise; so $\beta^\flat$ maps $\mathfrak a_Se_S$ onto $\mathfrak a_{[m]\setminus S}^{-1}\mathfrak a_{[m]}\,e^\vee_{[m]\setminus S}\otimes e_{[m]}$, the corresponding summand of the target, and is bijective. At $v\in V$, the same formulas for an $h_v$-orthonormal basis $(f_i)$ of $M_v$, whose dual basis is orthonormal, for which the $f_S$ are orthonormal and $\|f_{[m]}\|_v=1$, show that both maps send orthonormal bases to orthonormal bases. (c) By (b), Lemma~\ref{lem:basic}(a) and (Duality), $\mumax(\wedge^cM)=\mumax((\wedge^{m-c}M)^\vee)+\deg\wedge^mM=-\mumin(\wedge^{m-c}M)+\deg M$. By (Duality) and (a), $\mumin(\wedge^cM)=-\mumax((\wedge^cM)^\vee)=-\mumax(\wedge^c(M^\vee))$.
\end{proof}

\begin{lemma}[Filtration]\label{lem:filt}
Let $A$ be a saturated submodule of rank $a$ of a lattice $M$ of rank $m$, $B=M/A$, and $0\le c\le m$. For $0\le j\le c$ let $F^j\subseteq\wedge^cM$ be the image of $\wedge^jA\otimes\wedge^{c-j}M$ under the wedge product, and $F^{c+1}=0$. Then $F^{c+1}\subseteq F^c\subseteq\dots\subseteq F^0=\wedge^cM$ are saturated submodules, and $x\otimes\bar y\mapsto x\wedge y$ induces isometric isomorphisms $\psi_j\colon\wedge^jA\otimes\wedge^{c-j}B\to F^j/F^{j+1}$.
\end{lemma}

\begin{proof}
Take a pseudo-basis adapted to $A$. The image of $\wedge^jA\otimes\wedge^{c-j}M$ is generated by the products $(\mathfrak a_Te_T)\wedge(\mathfrak a_{S'}e_{S'})$ with $T\subseteq[a]$, $|T|=j$, $|S'|=c-j$; each is $\mathfrak a_{T\cup S'}e_{T\cup S'}$ up to sign, or $0$, and every $S$ with $|S\cap[a]|\ge j$ arises. Hence $F^j=\bigoplus_{|S\cap[a]|\ge j}\mathfrak a_Se_S$ is a direct summand, so the $F^j$ are saturated and decrease, and $F^j/F^{j+1}=\bigoplus_{|S\cap[a]|=j}\mathfrak a_S[e_S]$. The kernel of $\wedge^{c-j}M\to\wedge^{c-j}B$ is $\bigoplus_{S'\cap[a]\ne\emptyset}\mathfrak a_{S'}e_{S'}$, whose product with $\wedge^jA$ lies in $F^{j+1}$; so $\psi_j$ is well defined, and as $\wedge^{c-j}B=\bigoplus_{S'\subseteq[m]\setminus[a]}\mathfrak a_{S'}\bar e_{S'}$ it maps $\mathfrak a_T\mathfrak a_{S'}\,e_T\otimes\bar e_{S'}$ onto $\mathfrak a_{T\cup S'}[e_{T\cup S'}]$, hence is bijective. At $v\in V$ take an orthonormal basis $(f_i)$ of $M_v$ with $f_1,\dots,f_a$ spanning $A_v$. As above, $F^j_v$ is spanned by the $f_S$ with $|S\cap[a]|\ge j$, so the orthogonal complement of $F^{j+1}_v$ in $F^j_v$, which carries the quotient metric, has the orthonormal basis $f_S$, $|S\cap[a]|=j$. As $B_v$ has the metric of $A_v^\perp$ \cite[Definition~10.3(b)]{ant26p1}, the $\bar f_{a+1},\dots,\bar f_m$ are orthonormal, and $\psi_j$ maps the orthonormal basis $f_T\otimes\bar f_{S'}$ to the $f_{T\cup S'}$.
\end{proof}

\begin{lemma}[Antisymmetrization]\label{lem:alt}
Let $M$ be a lattice and $1\le c\le\rk M$. The map $\alpha_c\colon\wedge^cM\to M^{\otimes c}$, $x_1\wedge\dots\wedge x_c\mapsto\sum_{\sigma\in S_c}\sgn(\sigma)\,x_{\sigma(1)}\otimes\dots\otimes x_{\sigma(c)}$, satisfies $h_v(\alpha_cx,\alpha_cy)=c!\,h_v(x,y)$. Hence $\mumax(\wedge^cM)\le c\,\mumax(M)+\frac12\ln c!$.
\end{lemma}

\begin{proof}
For decomposable $x=x_1\wedge\dots\wedge x_c$ and $y=y_1\wedge\dots\wedge y_c$, with $\pi=\tau\sigma^{-1}$,
\[
\textstyle h_v(\alpha_cx,\alpha_cy)=\sum_{\sigma,\tau}\sgn(\sigma\tau)\prod_ih_v(x_{\sigma(i)},y_{\tau(i)})=\sum_\sigma\sum_\pi\sgn(\pi)\prod_jh_v(x_j,y_{\pi(j)})=c!\det h_v(x_j,y_k),
\]
and the identity extends by linearity. So $\alpha_c$ is injective with $\|\alpha_c\|_v=\sqrt{c!}$. For a nonzero saturated submodule $F\subseteq\wedge^cM$, (Images) and (Index) give $\mu(F)\le\mu(\alpha_c(F))+\frac12\ln c!\le\mumax(M^{\otimes c})+\frac12\ln c!$, and $\mumax(M^{\otimes c})=c\,\mumax(M)$ by Theorem~\ref{thm:cy}.
\end{proof}

\section{Exterior powers}\label{sec:ext}

For $r\ge1$ and $0\le e\le r$ let $D(r,e)$ be the supremum of $\mumax(\wedge^e\Gamma)-e\mu(\Gamma)$ over the semistable lattices $\Gamma$ of rank $r$ over $\cO$. André's question asks whether $D(r,e)=0$.

\begin{proposition}\label{prop:D}
\emph{(a)} $D(r,e)=D(r,r-e)$ and $0\le D(r,e)\le\frac12\ln\min(e!,(r-e)!)$. \emph{(b)} $D(r,e)=0$ if $e\in\{0,1,r-1,r\}$. \emph{(c)} $D(4,2)=0$. Hence $D(r,e)\le\kappa(r,e)$.
\end{proposition}

\begin{proof}
(a) Let $\Gamma$ be semistable of rank $r$ and slope $\mu$. By Lemma~\ref{lem:basic}(b), $\Gamma^\vee$ is semistable of slope $-\mu$, so $\mumax(\wedge^{r-e}(\Gamma^\vee))\le-(r-e)\mu+D(r,r-e)$, and by Lemma~\ref{lem:dual}(c)
\[
\mumax(\wedge^e\Gamma)=\deg\Gamma-\mumin(\wedge^{r-e}\Gamma)=r\mu+\mumax(\wedge^{r-e}(\Gamma^\vee))\le e\mu+D(r,r-e).
\]
So $D(r,e)\le D(r,r-e)$, and equality holds by symmetry. Lemma~\ref{lem:alt} gives $D(r,e)\le\frac12\ln e!$ for $e\ge1$, and $D(r,0)=0$; with the symmetry this gives the upper bound. $D(r,e)\ge0$ because $\wedge^e\Gamma$ has slope $e\mu$ (Tensor products), and semistable lattices of rank $r$ exist, e.g.\ $\cO^r$ with the metric $\sum_ix_i\bar y_i$, by \cite[Theorem~10.7(d)]{ant26p1}. (b) For $e\in\{0,r\}$ the lattice $\wedge^e\Gamma$ has rank one; $e=1$ is semistability; $e=r-1$ follows by symmetry. (c) is proved below.
\end{proof}

\begin{lemma}[Isotropy; a form of {\cite[Corollary~4.3]{cou23}}]\label{lem:iso}
Let $M$ be a lattice, $L$ a lattice of rank one, and $\beta\colon M\times M\to L$ an $\cO$-bilinear map such that $x\mapsto\beta(x,\cdot)$ is an isometric isomorphism $M\to M^\vee\otimes L$. If $M$ is not semistable and $M_1$ is the first nonzero term of its canonical filtration, then $\beta(M_1,M_1)=0$.
\end{lemma}

\begin{proof}
Let $f\colon M_1\to M_1^\vee\otimes L$, $f(x)=\beta(x,\cdot)|_{M_1}$; it is the isometry followed by the restriction $M^\vee\otimes L\to M_1^\vee\otimes L$, which is the quotient map of (Duality) tensored with $L$; so $\|f\|_v\le1$. By (Tensor products) and (Duality), $\mu(M)=-\mu(M)+\deg L$, so $\deg L=2\mu(M)$. Let $t=\mumax(M)>\mu(M)$. Then $\mumin(M_1)=t$ \cite[(10.3)]{ant26p1}, and by Lemma~\ref{lem:basic}(a) and (Duality) $\mumax(M_1^\vee\otimes L)=-t+2\mu(M)<t$. By the slope inequality, $f=0$.
\end{proof}

\begin{lemma}[Klein]\label{lem:klein}
Let $V$ be a vector space of dimension $4$ over a field of characteristic $0$, and $I\ne0$ a subspace of $\wedge^2V$ with $\theta\wedge\theta'=0$ for all $\theta,\theta'\in I$. Then $I$ is $\wedge^2P$ for a plane $P$, or $X\wedge H=\{x\wedge h:h\in H\}$ for a line $X$ in a $3$-space $H$, or $X\wedge V$ for a line $X$, or $\wedge^2H$ for a $3$-space $H$.
\end{lemma}

\begin{proof}
An element of rank $4$, $x_1\wedge y_1+x_2\wedge y_2$, has square $2\,x_1\wedge y_1\wedge x_2\wedge y_2\ne0$; so every $\theta\in I\setminus0$ is $x\wedge y$, with support $P(\theta)=\langle x,y\rangle$, and non-proportional $\theta,\theta'\in I$ have $\dim P(\theta)\cap P(\theta')=1$. If $\dim I=1$, $I=\wedge^2P$. Otherwise take independent $\theta_1,\theta_2\in I$, $X=P(\theta_1)\cap P(\theta_2)=\langle x\rangle$ and $H=P(\theta_1)+P(\theta_2)$; then $\theta_i=x\wedge y_i$ and $\langle\theta_1,\theta_2\rangle=X\wedge H$, which is $I$ if $\dim I=2$. If $\dim I\ge3$ and $X\subseteq P(\theta)$ for all $\theta\in I\setminus0$, then $I\subseteq X\wedge V$, of dimension $3$. Otherwise some $\theta_3\in I$ has $X\not\subseteq P_3=P(\theta_3)$; the lines $P_3\cap P(\theta_1)$ and $P_3\cap P(\theta_2)$ are distinct, as $P_3\cap X=0$, so $P_3\subseteq H$. If some $\theta\in I$ had $P=P(\theta)\not\subseteq H$, then $P\cap H$ would be a line containing $P\cap P(\theta_i)$ for $i=1,2,3$, hence a line in $X\cap P_3=0$. So $I\subseteq\wedge^2H$, of dimension $3$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:D}(c)]
This is \cite[Remark~25.18, fourth item]{ant26p1}; we give the details. Let $\Gamma$ be semistable of rank $4$ and slope $\mu$, so that $\deg Y\le\mu\rk Y$ for every saturated $Y\subseteq\Gamma$, and let $M=\wedge^2\Gamma$, of slope $2\mu$. By Lemma~\ref{lem:dual}(b), the wedge product $M\times M\to\wedge^4\Gamma$ satisfies the hypothesis of Lemma~\ref{lem:iso}. Suppose $M$ is not semistable, with first canonical term $M_1$, $\mu(M_1)=\mumax(M)>2\mu$. By Lemmas~\ref{lem:iso} and~\ref{lem:klein}, $M_1=M\cap I$ with $I$ as in Lemma~\ref{lem:klein} for $V=\Gamma_E$. Let $P$, $X$, $H$ also denote the saturated submodules $\Gamma\cap P$, $\Gamma\cap X$, $\Gamma\cap H$. By Lemma~\ref{lem:filt}, applied with $j=c=2$ to $P,H\subseteq\Gamma$, and with $A=X$, $j=1$, $F^2=\wedge^2X=0$ inside $\wedge^2H$ and $\wedge^2\Gamma$, the modules $\wedge^2P$, $\wedge^2H$, $X\wedge H\cong X\otimes H/X$ and $X\wedge\Gamma\cong X\otimes\Gamma/X$ are saturated submodules of $M$ with the $E$-spans of Lemma~\ref{lem:klein}; so $M_1$ is one of them. Their slopes, by (Tensor products) and (Additivity), are $\deg P\le2\mu$, $\frac23\deg H\le2\mu$, $\frac12(\deg X+\deg H)\le\frac12(\mu+3\mu)$ and $\frac13(2\deg X+\deg\Gamma)\le\frac13(2\mu+4\mu)$, all at most $2\mu$. This contradicts $\mu(M_1)>2\mu$.
\end{proof}

\begin{proposition}\label{prop:phi}
For every lattice $U$ over $\cO$ with canonical quotients $\Gamma_i$ of ranks $r_i$, and $0\le c\le\rk U$,
\[
\mumax(\wedge^cU)\ \le\ \Phi_U(c)=\max\Bigl\{\textstyle\sum_i\bigl(e_i\mu(\Gamma_i)+D(r_i,e_i)\bigr)\;:\;0\le e_i\le r_i,\ \sum_ie_i=c\Bigr\}.
\]
\end{proposition}

\begin{proof}
Induction on the length $s$ of the canonical filtration; for $s=1$ this is the definition of $D$. Let $s\ge2$, $A=U_1=\Gamma_1$ and $B=U/U_1$, whose canonical quotients are $\Gamma_2,\dots,\Gamma_s$ \cite[Corollary~10.8(c)]{ant26p1}. By Lemma~\ref{lem:filt} and \cite[Theorem~10.7(d)]{ant26p1}, applied to the chain of the distinct $F^j$, and Theorem~\ref{thm:cy}, $\mumax(\wedge^cU)\le\max_j\mumax(\wedge^j\Gamma_1\otimes\wedge^{c-j}B)=\max_j\bigl(\mumax(\wedge^j\Gamma_1)+\mumax(\wedge^{c-j}B)\bigr)$ over the $j$ with $0\le j\le r_1$ and $0\le c-j\le\rk B$. Bounding the first term by $j\mu(\Gamma_1)+D(r_1,j)$ and the second by $\Phi_B(c-j)$, the right side is at most $\Phi_U(c)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ext}]
\emph{Lower bound.} For $c=0$ both sides vanish. For $1\le c\le\delta$ let $k$ be such that $r:=\rk U_{k-1}<c\le\rk U_k$. Lemma~\ref{lem:filt} for $A=U_{k-1}\subseteq U_k$ and $j=r$, where $F^{r+1}=0$, shows that $\det U_{k-1}\otimes\wedge^{c-r}\Gamma_k$ is isometric to a saturated submodule of $\wedge^cU_k$, which is saturated in $\wedge^cU$ (Lemma~\ref{lem:filt} for $A=U_k\subseteq U$, $j=c$). Its slope is $\deg U_{k-1}+(c-r)\mu(\Gamma_k)=p_U(c)$, because $p_U$ is affine of slope $\mu(\Gamma_k)$ on $[\rk U_{k-1},\rk U_k]$.

\emph{Upper bound.} By Propositions~\ref{prop:phi} and~\ref{prop:D} and Lemma~\ref{lem:basic}(c), $\mumax(\wedge^cU)\le\max_e\sum_i\bigl(e_i\mu(\Gamma_i)+\kappa(r_i,e_i)\bigr)\le p_U(c)+\eta_U(c)$. Since $\kappa(r,e)\le\frac12\ln\min(e!,(r-e)!)$ and $\prod_in_i!\le(\sum_in_i)!$, $\sum_i\kappa(r_i,e_i)\le\frac12\min\bigl(\ln\prod_ie_i!,\ln\prod_i(r_i-e_i)!\bigr)\le\frac12\ln\min(c!,(\delta-c)!)$. If every $r_i\le4$, then $\eta_U(c)=0$. For semistable $U$, $p_U(c)=c\mu(U)$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:equiv}]
(ii)$\Rightarrow$(i): for semistable $\Gamma$, $p_\Gamma(e)=e\mu(\Gamma)=\mu(\wedge^e\Gamma)$. (i)$\Rightarrow$(ii): (i) says $D(r,e)=0$ for $r\le\delta$; the canonical quotients of $U$ have ranks at most $\delta$, so Proposition~\ref{prop:phi} and Lemma~\ref{lem:basic}(c) give $\mumax(\wedge^cU)\le p_U(c)$, and Theorem~\ref{thm:ext} gives equality. By Proposition~\ref{prop:D}, (i) holds if $\delta\le4$. The last assertion follows from (ii) and the first inequality of Theorem~\ref{thm:weyl}(a).
\end{proof}

\section{Proofs of Theorems~\ref{thm:weyl} and~\ref{thm:pf} and Proposition~\ref{prop:bost}}\label{sec:weyl}

\paragraph{Proof of Theorem~\ref{thm:weyl}.} (a) $L_\nu(U)$ is a saturated submodule of $T_\nu(U)$ with the induced metric \cite[Definition~15.10]{ant26p1}, so its saturated submodules are saturated in $T_\nu(U)$ and $\mumax(L_\nu(U))\le\mumax(T_\nu(U))=\sum_ga_g\mumax(\wedge^gU)$ by Theorem~\ref{thm:cy}, applied to the $\nu_1$ factors $\wedge^gU$ of $T_\nu(U)$. By Theorem~\ref{thm:ext}, $\mumax(\wedge^gU)\le p_U(g)+\eta_U(g)$, with $\eta_U(g)=0$ for $g\in\{1,\delta-1,\delta\}$ and $\eta_U(g)\le\frac12\ln\min(g!,(\delta-g)!)$.

(b) By \cite[Lemma~15.11(a)]{ant26p1}, $L_{\nu+\nu'}(U)$ is a saturated submodule of $L_\nu(U)\otimes L_{\nu'}(U)$ with the induced metric; Theorem~\ref{thm:cy} gives the subadditivity (if $\nu$ or $\nu'$ is $0$, then $L_0(U)=\cO$ and there is nothing to prove). Let $\nu'=\nu-\nu^\circ$, whose column lengths lie in $\{1,\delta-1,\delta\}$. By (a), $\mumax(L_{\nu'}(U))\le p_U(\nu')$, and by~\eqref{eq:251}, $\mumax(L_{\nu^\circ}(U))\le p_U(\nu^\circ)+\frac12\ln d(\nu^\circ)$; and $p_U$ is additive in the shape. Finally $\rk L_\nu(U)$ is the dimension of the irreducible representation $V_\nu(E)$ of highest weight $\nu$ \cite[Definition~15.10 and the paragraph after it]{ant26p1}, given by Weyl's formula $\prod_{i<j}(\nu_i-\nu_j+j-i)/(j-i)$, whose factors do not decrease when a shape is added to $\nu$. So $\rk L_{\nu^\circ}(U)\le\rk L_\nu(U)$ and $d(\nu^\circ)\le d(\nu)$.

(c) In each case $a_g\eta_U(g)=0$ for all $g$, so (a) gives $\mumax(L_\nu(U))\le p_U(\nu)$. If every column length $g$ of $\nu$ is the rank of a term $W_g$ of the canonical filtration, then $\deg W_g=p_U(g)$, and the lower bound in~\eqref{eq:251} gives equality. \qed

\paragraph{Proof of Theorem~\ref{thm:pf}.} (a) Write $\theta=\sum_jz_j$ with $z_j=u_j\wedge u'_j$, $u_j,u'_j\in U$, which is possible as $\wedge^2U$ is generated by such products. The elements of even degree of the exterior algebra commute and $z_j\wedge z_j=0$, so $\theta^{(r)}:=\sum_{j_1<\dots<j_r}z_{j_1}\wedge\dots\wedge z_{j_r}$ satisfies $r!\,\theta^{(r)}=\theta^{\wedge r}$ and lies in $\wedge^{2r}U$. Computing $\theta^{\wedge r}/r!$ from $\theta=\sum_{k\le r}x_k\wedge y_k$ gives $\theta^{(r)}=x_1\wedge y_1\wedge\dots\wedge x_r\wedge y_r\ne0$, an element of the line $\wedge^{2r}W_E$. Since $W$ is saturated of rank $2r$, $\wedge^{2r}W$ is a saturated submodule of $\wedge^{2r}U$ (Lemma~\ref{lem:filt}), so $\ell':=\wedge^{2r}U\cap E\theta^{(r)}=\wedge^{2r}W$ and $\deg\ell'=\deg W$.

\emph{Norms.} Let $v\in V$, let $f_1,\dots,f_{2r}$ be an $h_v$-orthonormal basis of $W_v$, and write $\theta=\sum_{i<j}a_{ij}f_i\wedge f_j$ with an antisymmetric matrix $A\in E_v^{2r\times2r}$ of singular values $s_1,\dots,s_{2r}$. The $f_i\wedge f_j$ are orthonormal, so $\|\theta\|_v^2=\sum_{i<j}|a_{ij}|^2=\frac12\sum_ks_k^2$. By the definition of the Pfaffian, $\theta^{(r)}=\Pf(A)\,f_1\wedge\dots\wedge f_{2r}$, so $\|\theta^{(r)}\|_v=|\Pf(A)|=|\det A|^{1/2}=\prod_ks_k^{1/2}$. By the inequality of arithmetic and geometric means,
\[
\textstyle\|\theta^{(r)}\|_v=\bigl(\prod_ks_k^2\bigr)^{1/4}\le\bigl(\frac1{2r}\sum_ks_k^2\bigr)^{r/2}=\bigl(\|\theta\|_v^2/r\bigr)^{r/2}.
\]

\emph{Ideals.} Write $\ell=\mathfrak a\theta$ and $\ell'=\mathfrak b\theta^{(r)}$ with fractional ideals $\mathfrak a,\mathfrak b$. For $\alpha\in\mathfrak a$, $\alpha\theta\in\wedge^2U$, so $(\alpha\theta)^{(r)}=\alpha^r\theta^{(r)}\in\wedge^{2r}U$ and $\alpha^r\in\mathfrak b$. For each prime $\mathfrak p$ some $\alpha\in\mathfrak a\setminus\mathfrak p\mathfrak a$ has $v_{\mathfrak p}(\alpha)=v_{\mathfrak p}(\mathfrak a)$; hence $v_{\mathfrak p}(\mathfrak b)\le rv_{\mathfrak p}(\mathfrak a)$ for all $\mathfrak p$, that is, $\mathfrak a^r\subseteq\mathfrak b$ and $\Nm(\mathfrak b)\le\Nm(\mathfrak a)^r$. By \cite[Definition~10.4]{ant26p1},
\[
\deg W=-\tfrac1N\ln\Nm(\mathfrak b)-\meanv\ln\|\theta^{(r)}\|_v\ge-\tfrac rN\ln\Nm(\mathfrak a)-r\meanv\ln\|\theta\|_v+\tfrac r2\ln r=r\deg\ell+\tfrac r2\ln r.
\]
This is the first inequality. The second follows from $\deg W\le p_U(2r)$ and $p_U(2r)/(2r)\le p_U(2)/2$ (Lemma~\ref{lem:basic}(c)).

(b) By Lemma~\ref{lem:dual}(a),(b), $\wedge^{\delta-2}U\cong(\wedge^2U)^\vee\otimes\det U\cong\wedge^2(U^\vee)\otimes\det U$. By Lemma~\ref{lem:basic}(a), a saturated rank-one submodule of $\wedge^{\delta-2}U$ is $\ell\otimes\det U$ with $\ell\subseteq\wedge^2(U^\vee)$ saturated of rank one, and its degree is $\deg\ell+\deg U\le p_{U^\vee}(2)+\deg U=p_U(\delta-2)$ by (a) for $U^\vee$ and Lemma~\ref{lem:basic}(c).

(c) Let $U$ be semistable of slope $\mu$, so $p_U(g)=g\mu$, and let $M$ be $\wedge^2U$ or $\wedge^{\delta-2}U$, of rank $n$. By (a) and (b), every saturated rank-one submodule of $M$ has slope at most $\mu(M)$. The same holds for $M^\vee\cong\wedge^2(U^\vee)$ or $\wedge^{\delta-2}(U^\vee)$ (Lemma~\ref{lem:dual}(a)), since $U^\vee$ is semistable (Lemma~\ref{lem:basic}(b)). If $Y\subseteq M$ is saturated of corank one, then $Y^\perp=(M/Y)^\vee\subseteq M^\vee$ is saturated of rank one and $\deg Y^\perp=\deg Y-\deg M$ by (Duality) and (Additivity); so $\deg Y-\deg M\le-\deg M/n$, that is, $\mu(Y)\le\mu(M)$. \qed

The bound in (a) is attained by $\theta=e_1\wedge e_2+e_3\wedge e_4$ in $\wedge^2\Z^4$, and it holds over every finite extension of $E$, as $p_U$ is invariant under extension of scalars \cite[Proposition~1.2]{bostchen13}.

\paragraph{Proof of Proposition~\ref{prop:bost}.} Scaling the metric of $E_i$ by a constant $u_i>0$ changes all slopes of $E_i$ by $-\frac12\ln u_i$ \cite[Lemma~10.5, (Scaling)]{ant26p1}, so it preserves semistability, and it scales the metric of $E_1\otimes\dots\otimes E_c$ by $\prod_iu_i$; so we may assume $\mu(E_i)=\mu$ for all $i$. The orthogonal sum $S=E_1\perp\dots\perp E_c$ is semistable of slope $\mu$ by \cite[Theorem~10.7(d)]{ant26p1}, and $\wedge^cS$ has slope $c\mu$. The module $\wedge^cS$ is the direct sum of the $\bigotimes_i\wedge^{k_i}E_i$ with $\sum_ik_i=c$, and the summand with all $k_i=1$ is the image of $e_1\otimes\dots\otimes e_c\mapsto e_1\wedge\dots\wedge e_c$. As the $E_i$ are mutually orthogonal, $\langle e_1\wedge\dots\wedge e_c,e'_1\wedge\dots\wedge e'_c\rangle_v=\det\langle e_a,e'_b\rangle_v=\prod_i\langle e_i,e'_i\rangle_v$, so this map is an isometry of $E_1\otimes\dots\otimes E_c$, of slope $c\mu$, onto a saturated submodule of $\wedge^cS$. If $\wedge^cS$ is semistable, then $\mumax(E_1\otimes\dots\otimes E_c)\le\mumax(\wedge^cS)=c\mu$, so the tensor product is semistable. \qed

\section{Open questions}\label{sec:open}

André's question for exterior powers, and with it (Q1), remains open for $\delta\ge5$ and $2\le c\le\delta-2$. The first open case is $D(5,2)=D(5,3)\in[0,\frac12\ln2]$; for semistable $U$ of rank $5$, Theorem~\ref{thm:pf}(c) leaves only saturated submodules of $\wedge^2U$ of ranks $2$ to $8$ as possible destabilizers. Non-rigorous numerical experiments (a second-order expansion of slopes near $\Z^\delta$, $\delta\le6$, and a random search in rank $5$) found no counterexample. (Q2) remains open for $\delta\ge5$ and shapes with many columns of lengths in $[2,\delta-2]$, such as $m\omega_g$, where~\eqref{eq:251} is the best bound known to us; by Corollary~\ref{cor:equiv}, a positive answer to André's question in ranks at most $\delta$ would remove the error term for all shapes. A possible route adapts the proof of \cite[Theorem~6.2]{chenyuan26}, whose auxiliary Specht lattices are semistable because the symmetric group acts absolutely irreducibly. For $\wedge^cU$ the natural auxiliary lattice is that of $\mathrm{SL}_\delta$-invariants $I_d\subseteq(\wedge^c\Z^\delta)^{\otimes d}$, on which this action is reducible if $2\le c\le\delta-2$; an estimate $-\mumin(I_d)/d\to0$ appears to be the missing input. We have not checked the other steps.

\end{document}